\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[paper=a4paper,textwidth=155mm,textheight=234mm,centering]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\OO}{\mathcal O}
\newcommand{\pp}{\mathfrak p}
\newcommand{\M}{\mathcal M}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Corr}{Corr}
\DeclareMathOperator{\Frac}{Frac}
\hypersetup{pdftitle={Recovering Berkovich Spectra from Lorentzian Determinants}}
\title[Recovering Berkovich Spectra from Lorentzian Determinants]
{Recovering Berkovich Spectra\\from Lorentzian Determinants}
\author{}
\date{}

\begin{document}
\begin{abstract}
Let $w$ be a nonnegative function on a commutative ring with
$w(0)=0$ and $w(1)=1$. Weighting maximal minors by $w$ gives
Lorentzian polynomials in every rank if and only if $\sqrt w$ is
a multiplicative seminorm. Two families of four columns recover the
two seminorm axioms. On a normed ring, under the bound
$w\le C\|\cdot\|^2$, a uniform normalized Heron defect
$\varepsilon<1$ on these families determines a unique Berkovich
point at finite logarithmic distance from $\sqrt w$. The sharp
distance bound is $\operatorname{arctanh}\sqrt\varepsilon$.
At each fixed bound $\varepsilon$ the space of approximate solutions
strongly deformation retracts onto the squared spectrum. For multiplicative
weights we compute the exact defect, the range of Lorentzian powers
and the largest rank-two pair covariance. Products at inequivalent
places give explicit laws approaching the extremal covariance $1/4$.
\end{abstract}
\maketitle
\noindent\textbf{AI use:} This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.

\section{Two determinant tests}

Let $R$ be a nonzero commutative ring with identity. A \emph{weight}
is a function $w:R\to\R_{\ge0}$ with $w(0)=0$ and $w(1)=1$.
Apply $w$ to the six maximal minors of a two-by-four matrix,
placing the results above the diagonal of a symmetric matrix with
zero diagonal. For two pairs of parallel columns we obtain
\[
 P(a,b)=\begin{pmatrix}1&a&0&0\\0&0&1&b\end{pmatrix}
 \quad\longmapsto\quad
 \begin{pmatrix}0&B\\B^{\mathsf T}&0\end{pmatrix},
 \qquad B=\begin{pmatrix}1&w(b)\\w(a)&w(ab)\end{pmatrix}.
\]
Each nonzero singular value of $B$ contributes one positive eigenvalue.
Thus the matrix has just one positive eigenvalue precisely when
$w(ab)=w(a)w(b)$.

Now take
\[
 A(x,y)=\begin{pmatrix}0&1&1&1\\1&0&x&x+y\end{pmatrix}.
\]
Its minors in lexicographic order are $-1,-1,-1,x,x+y,y$.
Once the parallel columns have given multiplicativity, $w(-1)=1$.
For this second matrix the same signature condition says that
$\sqrt{w(x)},\sqrt{w(y)},\sqrt{w(x+y)}$ are the sides of a
possibly degenerate triangle.

For $G\in R^{d\times N}$ put
\begin{equation}\label{eq:basis}
 B_{G,w}(z)=\sum_{\substack{J\subseteq[N]\\ |J|=d}}
     w(\det G_J)z^J,\qquad z^J=\prod_{j\in J}z_j .
\end{equation}
We take columns in increasing order and the empty minor to be one.
For two rows the symmetric matrix just constructed is the Hessian
of \eqref{eq:basis}. A multiplicative seminorm is a multiplicative
weight satisfying the triangle inequality.

\begin{theorem}\label{thm:characterization}
For a weight $w$ the following are equivalent.
\begin{enumerate}
\item $B_{G,w}$ is Lorentzian for every finite matrix $G$ over $R$.
\item The Hessians for $P(a,b)$ and $A(x,y)$ have at most one
positive eigenvalue for all $a,b,x,y\in R$.
\item $\sqrt w$ is a multiplicative seminorm.
\end{enumerate}
\end{theorem}

To measure failure of the signature condition, let $c_{ij}$ be
the six nonnegative coefficients of a multiaffine quadratic form on four variables.
Form the three products of opposite edges
\[
 h=(c_{12}c_{34},c_{13}c_{24},c_{14}c_{23}).
\]
The Hessian has determinant $-\Delta(h)$, where
\begin{equation}\label{eq:heron}
 \Delta(a,b,c)=2(ab+bc+ca)-a^2-b^2-c^2.
\end{equation}
By the four-element criterion of Huang, Huh, Micha{\l}ek, Wang and
Wang \cite[Definition 1.3 and Proposition 3.1]{HHMWW}, the signature
condition is $\Delta(h)\ge0$, including at zero coefficients.
Indeed any three-by-three principal submatrix has
at most one positive eigenvalue, by its trace and determinant
and passage to the limit. By interlacing there are at most two.
If there are two, both remaining eigenvalues are negative, since
the trace is zero and the largest eigenvalue dominates every
eigenvalue in absolute value. Thus two positive eigenvalues are
equivalent to positive determinant. Finally,
$\Delta(a,b,c)=4ac-(b-a-c)^2$ gives the triangle test on the
square roots. For a triangle it is sixteen times the squared
area by Heron's formula. Applied to $A(x,y)$, the test proves the equivalence
of (2) and (3), since $x=(x+y)-y$ and $y=(x+y)-x$.

Define
\begin{equation}\label{eq:normalized}
 e(h)=\frac{\max\{0,-\Delta(h)\}}{(h_1+h_2+h_3)^2},
 \qquad e(0,0,0)=0 .
\end{equation}
Write $D(w)$ for the supremum of $e(h)$ over the two families
$P(a,b)$ and $A(x,y)$. For a normed ring with submultiplicative
norm let $\M(R)$ be the Berkovich spectrum of multiplicative
seminorms bounded by a constant times the norm. Give all function
spaces the topology of pointwise convergence. For $C\ge1$ put
\[
 X_{\varepsilon,C}=
 \{w\text{ a weight on }R:\ w\le C\|\cdot\|^2,\ D(w)\le\varepsilon\}.
\]

\begin{theorem}[Recovery of the spectrum]\label{thm:spectrum}
Let $0\le\varepsilon<1$ and put
$r=(1+\sqrt\varepsilon)/(1-\sqrt\varepsilon)$.
For every $w\in X_{\varepsilon,C}$ the formula
\[
 p_w(x)=\lim_{n\to\infty} w(x^n)^{1/(2n)}
\]
defines a point of $\M(R)$, and
\begin{equation}\label{eq:comparison}
 r^{-1/2}p_w(x)\le\sqrt{w(x)}\le r^{1/2}p_w(x)\qquad(x\in R).
\end{equation}
The point $p_w$ is unique among multiplicative seminorms comparable
with $\sqrt w$ by any finite factor. The factor $\sqrt r$ is optimal.

Squaring identifies $\M(R)$ homeomorphically with $X_{0,C}$.
The straight segments
\[
 H(w,t)=(1-t)w+t p_w^2,\qquad 0\le t\le1,
\]
give a strong deformation retraction of $X_{\varepsilon,C}$
onto $X_{0,C}$.
\end{theorem}

The parallel pairs estimate the error in multiplication. Taking
powers removes this error. The second family controls addition,
and the value at $2$ determines how much of this control survives
the limit. The key fact is that the optimal constant in the
inequality $w(x+y)\le K\max(w(x),w(y))$ can only decrease.

The two tests come from the three-term Pl\"ucker relation over
the triangular hyperfield. Viro \cite[\S\S5.5--5.6]{Viro}
identifies multiplicative seminorms with maps to the triangle
hyperfield. Baker--Huh--Kummer--Lorscheid
\cite[Lemma 2.14, Theorem 3.1 and Proposition 3.3]{BHKL2}
relate its squared coordinates to Lorentzian polynomials.
On five variables the triangle inequalities on all four-element
restrictions of a multiaffine quadratic form with positive coefficients
can hold while its
Hessian has more than one positive eigenvalue \cite[\S7]{BHKL2}.
In Theorem~\ref{thm:characterization} the same function supplies
the coefficients of every matrix. The parallel pairs force that
function to respect multiplication, and the resulting absolute
value controls the full Hessian.

For a product of absolute values, two positive directions can
persist in the limit. Take distinct primes $p,q$ and columns
$(1,t)^{\mathsf T}$ with slopes
\[
                   0,\quad p^n,\quad q^n,\quad p^n+q^n .
\]
The two $p$-adically close pairs cross the two $q$-adically close
pairs. Weight each minor by the product of positive powers of its
two local absolute values. After normalization to total mass one,
the limiting law gives equal mass to the two remaining edges.
Section~\ref{sec:places} derives this phenomenon for arbitrary
finite families of places.

\section{From four columns to all ranks}

For a multiplicative seminorm $p$ the ideal $\pp=p^{-1}(0)$ is
prime. Indeed the triangle inequality gives additive closure,
and multiplicativity gives absorption and primality. The bound
$|p(x)-p(y)|\le p(x-y)$ makes $p$ constant on cosets of $\pp$.
Thus
\[
           |\bar x/\bar y|=p(x)/p(y)
           \qquad(y\notin\pp)
\]
defines an absolute value on $F=\Frac(R/\pp)$. If this value is
Archimedean, completion and Ostrowski's theorem
\cite[Theorem 5.3.16]{Sharifi} give an embedding $F\hookrightarrow\C$
under which the value is the usual modulus raised to a power
$0<s\le1$. In the other case it is ultrametric.

A kernel $k$ is of \emph{negative type} if it is symmetric with zero
diagonal and $\sum_{i,j}u_i u_j k(t_i,t_j)\le0$ on every finite
list whenever the real numbers $u_i$ sum to zero.

\begin{lemma}\label{lem:negative}
For every absolute value on a field, $|x-y|^2$ is of negative type.
For an ultrametric absolute value, every positive power of $|x-y|$
is of negative type.
\end{lemma}
\begin{proof}
For an ultrametric configuration let $0=r_0<r_1<\cdots<r_m$
list the distances together with zero. For $\beta>0$,
\[
 |t_i-t_j|^\beta=\sum_{h=1}^m(r_h^\beta-r_{h-1}^\beta)
                         1_{|t_i-t_j|\ge r_h}.
\]
The relation $|t_i-t_j|<r_h$ partitions the indices into classes.
On zero-sum coefficients the form of the indicator is
$-\sum_L(\sum_{i\in L}u_i)^2$, summed over these classes.

In the Archimedean case we need the Euclidean kernel of exponent
$\beta=2s$ on $\C=\R^2$. For $0<\beta<2$ use the Fourier
representation underlying Schoenberg's theorem \cite[\S5]{Schoenberg},
\[
 |t|^\beta=c_\beta\int_{\R^2}
       \frac{1-\cos\langle \xi,t\rangle}{|\xi|^{2+\beta}}\,d\xi .
\]
Quadratic vanishing at zero and boundedness at infinity give
convergence. Rotation and scaling give the formula with $c_\beta>0$.
On zero-sum coefficients the numerator contributes
$-|\sum_i u_i\exp(\mathrm i\langle\xi,t_i\rangle)|^2$.
For $\beta=2$ the form itself equals $-2|\sum_i u_i t_i|^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:characterization}]
We use the closed Lorentzian cone \cite[Theorem 2.25]{BH}.
A nonzero multiaffine homogeneous polynomial of degree $d\ge2$
with nonnegative coefficients is Lorentzian exactly when its support
is the set of bases of a matroid and each derivative of order $d-2$
in coordinate directions has Hessian with at most one positive
eigenvalue. We include zero and all nonnegative homogeneous
polynomials of degrees zero and one. This gives (1)$\Rightarrow$(2).

It remains to pass from (3) to (1). Take $p=\sqrt w$ and reduce
$G$ over $F$ as above. The coefficients are $|\det\bar G_J|^2$.
Deficient row rank gives the zero polynomial. In full row rank the
support consists of the bases of the represented matroid.

For $d\ge2$, differentiate in a set $S$ of $d-2$ columns.
Repetitions or dependent columns give zero. Otherwise quotient
$F^d$ by their span. In the two-dimensional quotient the minor
on $S\cup\{i,j\}$ is, up to sign, a fixed nonzero scalar times the
determinant of the two projected columns. Discard zero columns,
which give zero rows of the Hessian. Over an infinite field one can
choose a linear functional nonzero on all remaining columns, so
in suitable coordinates they are $c_i(1,t_i)^{\mathsf T}$.
Up to a common positive scalar the Hessian is
\[
       \diag(|c_i|^2)\,\bigl(|t_i-t_j|^2\bigr)_{i,j}\,\diag(|c_i|^2).
\]
The middle matrix is nonpositive on a hyperplane by
Lemma~\ref{lem:negative}. Congruence preserves inertia.

Over a finite field the absolute value is trivial. The entries
are one between distinct parallel classes and zero within a class.
On the zero-sum hyperplane the form is again minus the sum of the
squared class sums. This proves the required signature in every case.
\end{proof}

For a multiplicative weight $w$ the proof also characterizes
negative type of $w(x-y)$ by its restriction to three-point lists.
Indeed on $(x,0,x+y)$ with coefficients $(-u-v,u,v)$ the matrix is
\[
 \begin{pmatrix}-2a&c-a-b\\c-a-b&-2b\end{pmatrix},
 \qquad (a,b,c)=(w(x),w(y),w(x+y)).
\]
Its determinant is $\Delta(a,b,c)$. Nonnegativity of these
determinants gives the seminorm, and Lemma~\ref{lem:negative}
then applies to every list.

\begin{corollary}\label{cor:optimal-columns}
In each rank $d\ge2$ the least width for a universal test is $d+2$.
\end{corollary}
\begin{proof}
Adjoin $d-2$ coordinate columns in a complementary summand to either
test matrix, placing them first in the column order and using the
first $d-2$ rows for them. Differentiating in these variables
recovers the exact quadratic, even before multiplicativity is known.
A failure occurs, for example, for $w(n)=|n|^4$ on $\Z$ at $A(1,1)$.

Widths at most $d$ give zero or a monomial. In width $d+1$ any
positive coefficients $a_i$ on the monomials missing column $i$
give $(\prod_i a_i)e_d(z_1/a_1,\ldots,z_{d+1}/a_{d+1})$, where
$e_d$ is elementary symmetric. This is Lorentzian, and limits
allow zero coefficients.
\end{proof}

\section{Recovery of analytic points}

For any weight define
\[
 K(w)=\inf\{K\ge1:\ w(x+y)\le K\max(w(x),w(y))\text{ for all }x,y\in R\}.
\]
An empty infimum is $\infty$. A finite infimum satisfies every
defining inequality. The next lemma gives the ring version of the
classical computation of the Artin constant
\cite[Theorem 1.14]{Clark}. We write $n$ for $n1_R$ in evaluations.

\begin{lemma}\label{lem:artin}
If $v$ is multiplicative and $K(v)<\infty$, then
$K(v)=\max\{1,v(2)\}$. If $K(v)>1$, there is a unital homomorphism
$\sigma:R\to\C$ with
\[
                   v(x)=|\sigma(x)|^{\log_2 K(v)}.
\]
\end{lemma}
\begin{proof}
Put $K=K(v)$. The case $K=1$ is immediate. Otherwise let
$\alpha=\log_2 K$ and $p=v^{1/\alpha}$. Padding with zeros and
adding in pairs gives
\[
 v\Big(\sum_{j=1}^m u_j\Big)
 \le K^{\lceil\log_2m\rceil}\max_jv(u_j)
 \le Km^\alpha\max_jv(u_j).
\]
In particular $v(m)\le Km^\alpha$. Bounding the binomial sum
and then its integer coefficients gives
\[
\begin{split}
 v(x+y)^n
 &\le K^2(n+1)^\alpha
 \max_{0\le j\le n}\left(\binom nj p(x)^j p(y)^{n-j}\right)^\alpha\\
 &\le K^2(n+1)^\alpha (p(x)+p(y))^{\alpha n}.
\end{split}
\]
Taking $1/(\alpha n)$ powers and passing to the limit proves that
$p$ is a multiplicative seminorm. It cannot be ultrametric, since
then $K=1$. The field construction in Section~2 gives $p=|\sigma|^s$
with $0<s\le1$. The complex triangle inequality gives
$K\le2^{s\alpha}$ and $1+1$ gives equality. Thus $s=1$.
\end{proof}

\subsection{Multiplicative approximation}

For $0\le\varepsilon<1$ keep $r$ as in Theorem~\ref{thm:spectrum}
and set
\begin{equation}\label{eq:threshold}
 K_\varepsilon=
 \frac{2(1+\varepsilon+\sqrt{1+3\varepsilon})}{1-\varepsilon}.
\end{equation}

\begin{proposition}\label{prop:homogenize}
If $D(w)\le\varepsilon$, then
\[
       v(x)=\lim_{n\to\infty} w(x^n)^{1/n}
\]
is the unique multiplicative weight comparable with $w$ by a finite
factor. It satisfies
\[
       r^{-1}v\le w\le rv,\qquad K(v)\le K(w)\le K_\varepsilon .
\]
\end{proposition}
\begin{proof}
For $P(a,b)$ the opposite products are $0,w(ab),w(a)w(b)$.
The defect bound reads
\[
 |w(ab)-w(a)w(b)|\le\sqrt\varepsilon\,(w(ab)+w(a)w(b)).
\]
Equivalently,
\begin{equation}\label{eq:mult}
 r^{-1}w(a)w(b)\le w(ab)\le r w(a)w(b).
\end{equation}
Thus $w(ab)>0$ exactly when both factors have positive weight.
In particular $w(-1)>0$. For $A(x,y)$ the three products are
$w(-1)$ times $w(x),w(y),w(x+y)$ in some order. The common factor
cancels from \eqref{eq:normalized}.

Put $a=w(x)$, $b=w(y)$, $c=w(x+y)$, $m=\max(a,b)$.
If $m=0$ then $c=0$, since otherwise the defect is one.
If $m>0$ and $T=c/m>4$, then
$-\Delta(a,b,c)\ge c^2-4mc$ and $a+b+c\le c+2m$. Hence
\begin{equation}\label{eq:lower-defect}
 e(a,b,c)\ge \frac{T(T-4)}{(T+2)^2}.
\end{equation}
The right side increases from zero to one on $[4,\infty)$.
Solving for $T$ gives $K(w)\le K_\varepsilon$.

On the positive locus we apply the stability argument of Hyers
\cite{Hyers,Tabor} to the logarithm. Put $f(n)=\log w(x^n)$
and $\delta=\log r$. Iterating \eqref{eq:mult} gives
$|f(mn)-mf(n)|\le(m-1)\delta$. Interchanging $m,n$ yields
\[
 \left|\frac{f(n)}n-\frac{f(m)}m\right|
 \le\frac{\delta}{n}+\frac{\delta}{m}.
\]
The limit exists and $|f(n)-n\log v(x)|\le\delta$.
On the zero locus every power has weight zero. This proves
comparability everywhere. Apply \eqref{eq:mult} to $x^n,y^n$
and take $n$-th roots to obtain exact multiplicativity.
Taking powers likewise forces any comparable multiplicative weight
to equal $v$.

Comparability first gives $K(v)\le r^2K(w)<\infty$.
To remove the factor $r^2$, double $1_R$ successively. This gives
$w(2^n)\le K(w)^n$, whence $v(2)\le K(w)$.
Lemma~\ref{lem:artin} finishes the proof.
\end{proof}

\subsection{The straight-line retraction}

\begin{proof}[Proof of Theorem~\ref{thm:spectrum}]
For $w\in X_{\varepsilon,C}$, Proposition~\ref{prop:homogenize}
and submultiplicativity give
\[
 v(x)=\lim_n w(x^n)^{1/n}\le\|x\|^2,\qquad
 v(2)^n\le\|2^n1_R\|^2\le4^n\|1_R\|^2.
\]
Thus $K(v)=\max(1,v(2))\le4$. If $K(v)=1$, then $\sqrt v$ is
ultrametric. Otherwise Lemma~\ref{lem:artin} expresses $\sqrt v$
as the modulus of a homomorphism to $\C$ raised to an exponent
at most one. Hence $p_w=\sqrt v$ is a bounded multiplicative
seminorm. An ultrametric base norm gives $v(2)\le1$ by the same
estimate. Uniqueness and \eqref{eq:comparison} follow from the
proposition.

Every bounded multiplicative seminorm $p\le C'\|\cdot\|$ satisfies
$p(x)^n\le C'\|x\|^n$, so $p\le\|\cdot\|$. By
Theorem~\ref{thm:characterization}, squaring and taking square roots
give inverse continuous maps between $\M(R)$ and $X_{0,C}$.
The map $w\mapsto v$ is continuous as well. Indeed
\[
       r^{-1/n}v(x)\le w(x^n)^{1/n}\le r^{1/n}v(x)
\]
gives uniform convergence in $w$ at each $x$, since $v(x)\le\|x\|^2$.

We show that the entire segment from $v$ to $w$ satisfies both
tests. For the additive test the allowed triples $h$ form the convex cone
\[
       h\ge0,\qquad \sqrt2\,\|h\|_2\le
                        \sqrt{1+\varepsilon}\,\|h\|_1 .
\]
The common factor at $-1$ stays positive. Thus the raw triples
on the segment satisfy the additive test by convexity.

For multiplication take $v(x)v(y)>0$ and write
\[
 a=\frac{w(x)}{v(x)},\qquad b=\frac{w(y)}{v(y)},\qquad
 c=\frac{w(xy)}{v(xy)} .
\]
Then $a,b,c\in[r^{-1},r]$ and $c/r\le ab\le rc$. The mixed term
obeys the same bounds relative to $1+c$, since
\[
 \frac{1+c}{r}\le2\sqrt{c/r}\le a+b
       \le r+ab/r\le r+c\le r(1+c).
\]
The first inequality uses $r^{-1}\le c\le r$, and the upper
bound on $a+b$ follows from $(r-a)(r-b)\ge0$. For $s+t=1$,
$s,t\ge0$, compare
\[
 (s+ta)(s+tb)=s^2+st(a+b)+t^2ab,\qquad
 s+tc=s^2+st(1+c)+t^2c.
\]
Term by term the first expression lies between $1/r$ and $r$
times the second. This proves \eqref{eq:mult} along the segment.
When $v(x)v(y)=0$ both sides vanish throughout. The norm bound
also persists, and the segment is constant for $w\in X_{0,C}$.
\end{proof}

\subsection{Sharpness}

On the common positive locus, \eqref{eq:comparison} bounds the
logarithmic distance by $\tfrac12\log r=\operatorname{arctanh}
\sqrt\varepsilon$. It also gives
\[
             |\sqrt{w(x)}-p_w(x)|\le(\sqrt r-1)\|x\|.
\]
Both bounds are attained on $\Z$ with the trivial norm. Give
$\pm1$ weight one and every other nonzero integer weight $r$.
Here $C=r$ and $p_w$ is trivial.

In fact the defect is at most $\varepsilon$ on \emph{every}
two-by-four integer matrix. The three opposite products of weights
belong to $\{0,1,r,r^2\}$. By the Pl\"ucker relation the underlying
integer products satisfy $U-V+W=0$. If $r>1$ and one weighted
product is $r^2$, its integer product has modulus at least four,
so one other has modulus at least two. Thus in a nonzero triple
the two largest weights have ratio at most $r$. For $a\ge b\ge c\ge0$
with $b>0$, the expression
\[
 -\frac{\Delta(a,b,c)}{(a+b+c)^2}
       =2\frac{a^2+b^2+c^2}{(a+b+c)^2}-1
\]
is nonincreasing in $c$, since $c(a+b)\le a^2+b^2$. Therefore
$e(a,b,c)\le((a-b)/(a+b))^2\le\varepsilon$.
Equality holds at $P(2,2)$, proving optimality in
Theorem~\ref{thm:spectrum}.

When $C=1$, both $\sqrt w$ and $p_w$ are bounded by the norm,
so the sharp absolute error becomes $(1-r^{-1/2})\|x\|$.
For equality give nonzero multiples of a prime $\ell$ weight
$1/r$ and all other nonzero integers weight one. The multiplicative
test is sharp at $P(\ell,\ell)$. In each additive triple the
maximum occurs at least twice, and homogenization again gives
the trivial point.

\subsection{Finite logarithmic distance}

Write $D_4(w)$ for the supremum of \eqref{eq:normalized} on all
two-by-four matrices. Two weights have finite logarithmic distance
if they have the same zeros and the difference of their logarithms
is bounded on the common positive locus.

\begin{corollary}\label{cor:distance}
For $w\le C\|\cdot\|^2$ one has
\[
 D(w)<1\quad\Longleftrightarrow\quad D_4(w)<1
 \quad\Longleftrightarrow\quad
 \sqrt w\text{ is at finite logarithmic distance from }\M(R).
\]
\end{corollary}
\begin{proof}
The first condition gives the third by Theorem~\ref{thm:spectrum}.
Suppose $L^{-1}p^2\le w\le Lp^2$ with $L\ge1$ and $p\in\M(R)$.
On any four columns the opposite products for $p^2$ have square
roots forming a triangle. Hence either all three products vanish
or the largest is at most four times the second largest. Passing
to $w$ changes each product by at most a factor $L^2$. The new
ratio is at most $4L^4$. The estimate by the two largest entries
above gives
\[
       D_4(w)\le\left(\frac{4L^4-1}{4L^4+1}\right)^2<1.
\]
Finally $D(w)\le D_4(w)$.
\end{proof}

Uniformity enters twice. On $\F_p[T]$ with the
complete discrete norm $\|f\|=2^{\deg f}$ for $f\ne0$, set
$w(f)=2^{\operatorname{ord}_T(f)}$ for $f\ne0$. This multiplicative
weight is bounded by the norm. Each individual test has defect
less than one, yet $A(1+T^n,-1)$ gives $(1,1,2^n)$ up to permutation,
with defect tending to one. Any comparable multiplicative weight
equals $w$ by taking powers, and $\sqrt w$ violates the triangle
inequality for large $n$.

On the union of the spaces $X_{\varepsilon,C}$ over $\varepsilon<1$,
the recovery map can be discontinuous. On $\Z$ with its ordinary
norm take $w_m(n)=\min(n^2,m^2)$ for $m\ge1$. Each $w_m$ is
comparable with the trivial weight, so $D(w_m)<1$ and $p_{w_m}$
is trivial. Yet $w_m(n)\to n^2$ pointwise, and the limiting
weight recovers the ordinary absolute value.

\subsection{Finite systems of inequalities}

The spaces $X_{\varepsilon,C}$ are compact. Indeed their
conditions are closed in $\prod_{x\in R}[0,C\|x\|^2]$ after
clearing the denominator in \eqref{eq:normalized}. Equivalently
one may use \eqref{eq:mult} and the raw additive cone. These
quadratic constraints give a presentation as an inverse limit
of compact basic semialgebraic sets, imposing on each finite
subset containing $0,1$ all relations whose labels it contains.
Compatible assignments give exactly the global functions.

For $X_{0,C}$ this recovers the usual pointwise topology of the
spectrum \cite[Definition 2.2.2.1]{Temkin}. Squaring commutes with
pullback by bounded unital homomorphisms. A point extends uniquely
to the completion since $|p(a)-p(b)|\le\|a-b\|$. The extension
is multiplicative by continuity and its evaluations are uniform
limits of evaluations on $R$, giving a homeomorphism of spectra.
For the tropical hyperfield description over a non-Archimedean
field see Jun \cite[Proposition 5.1 and Lemma 5.3]{Jun}.

\begin{corollary}\label{cor:integers}
The weights on $\Z$ passing the two exact tests are, on positive
integers,
\[
 n^\beta\ (0\le\beta\le2),\qquad
 \ell^{-\gamma v_\ell(n)}\ (\gamma>0),\qquad
 1_{\ell\nmid n},
\]
extended evenly, where $\ell$ is prime. They form the squared
spectrum for the ordinary absolute value on $\Z$.
\end{corollary}
\begin{proof}
A zero kernel gives an absolute value on $\Q$, hence the first
two families by Ostrowski's theorem \cite[Theorem 5.2.31]{Sharifi},
including the trivial value at $\beta=0$. Kernel $(\ell)$ gives
the trivial value on $\F_\ell$ \cite[Exercise 2.1.2.3(vii)]{Temkin}.
All these weights are bounded by $n^2$. As $\gamma\to\infty$,
the second family tends to the third. The limiting polynomial is
the basis polynomial after reduction modulo $\ell$ in full row
rank, and zero in deficient row rank.
\end{proof}

\section{Powers, stability and pair covariance}

Write $v_t(x)=v(x)^t$ for $t>0$ and $v_0=1_{v>0}$.
Let $\Theta(v)$ consist of the $t\ge0$ for which $B_{G,v_t}$
is Lorentzian for every $G$. A single positive $t\in\Theta(v)$
forces multiplicativity of $v$ by the parallel pairs.
At $t=0$ the condition is precisely that $v^{-1}(0)$ be a
prime ideal. We henceforth take $v$ multiplicative.

For complex matrices of full row rank the squared absolute maximal minors
give a stable Gram determinant \cite[Lemma 5.7]{BHKL1}. Their powers
in $[0,1]$ are Lorentzian by the coefficientwise power theorem
of Anari--Liu--Oveis Gharan--Vinzant
\cite[Theorem 1.7 and Corollary 1.8]{ALOV} and the equivalence
with strong log-concavity \cite[Theorem 2.30]{BH}. See also
\cite[Theorems 4.16 and 5.1]{BHKL1} for the boundary obstruction
from uniform minors. Over an ultrametric field the negative
logarithms of absolute maximal minors give a valuated matroid
in full row rank, so the positive powers are covered by
\cite[Theorem 3.14]{BH} and \cite[Proposition A.3]{BHKL2}.
For a weight on a ring the entire range can be read from $K(v)$
and the zero locus.

\begin{theorem}\label{thm:powers}
Put $K=K(v)$ and $\pp=v^{-1}(0)$. Then
\[
 \Theta(v)=
 \begin{cases}
 [0,\infty),&K=1,\\
 [0,2/\log_2K],&1<K<\infty,\\
 \{0\},&K=\infty,\quad\pp\text{ prime},\\
 \varnothing,&K=\infty,\quad\pp\text{ not prime}.
 \end{cases}
\]
For $1<K<\infty$ the positive endpoint $t_*=2/\log_2 K$ is the
unique exponent giving real stability for every matrix, with zero
allowed. In the remaining cases there is no such exponent.
\end{theorem}
\begin{proof}
For $t>0$, $K(v_t)=K^t$. By Lemma~\ref{lem:artin} and
Theorem~\ref{thm:characterization} the condition is exactly
$K^t\le4$. Indeed a seminorm $\sqrt{v_t}$ forces this bound, and
when the bound holds the square root is ultrametric or a power
at most one of a complex modulus. For finite $K$, the defining
inequality ensures additive closure of $\pp$, so $0\in\Theta(v)$.

A real stable polynomial has no zero when all variables have
positive imaginary part. For $1<K<\infty$ take the homomorphism
of Lemma~\ref{lem:artin} and put $U=\sigma(G)$. Cauchy--Binet gives
\begin{equation}\label{eq:gram}
           B_{G,v_{t_*}}(z)=\det(U\diag(z)U^*).
\end{equation}
In full row rank the matrix has positive definite imaginary part
when every $\operatorname{Im}z_j>0$. In deficient rank the
polynomial vanishes identically.

For necessity, homogeneous stable polynomials with nonnegative
coefficients are Lorentzian \cite[Proposition 2.2]{BH}.
A single further matrix determines the value at $2$. Use the
weighted Fano polynomial of Choe--Oxley--Sokal--Wagner
\cite[Example 11.5]{COSW}, with columns
\[
 e_1,\ e_1+e_2,\ e_2,\ e_2+e_3,\ e_3,\ e_1+e_3,\ e_1+e_2+e_3 .
\]
Over $\Z$ the minor on $246$ has modulus two and all others have
modulus zero or one. Set the coordinate-column variables equal to
$z$, the pair-sum variables to $1$, and the last variable to $-1$.
For the ordinary squared minors the Gram matrix becomes $(z+1)I_3$,
since the three pair sums contribute $I_3+\mathbf1\mathbf1^{\mathsf T}$.
For $v_t$ the specialization is therefore
\[
                       (z+1)^3+v_t(2)-4.
\]
Real specialization preserves stability or gives zero by Hurwitz's
theorem. The displayed cubic has only real roots precisely when
$v_t(2)=4$. This excludes $t=0$ and, among the admissible positive
powers, selects exactly $t_*$.
\end{proof}

\subsection{The exact uniform defect}

For multiplicative $v$, the signed Pl\"ucker identity $U+W=V$
gives opposite products $(v(U),v(V),v(W))$. Since $A(x,y)$ realizes
every additive triple up to permutation,
\[
 E(v):=\sup_{x,y\in R}e\bigl(v(x),v(y),v(x+y)\bigr)=D(v)=D_4(v).
\]

\begin{theorem}\label{thm:defect}
With $K=K(v)$,
\begin{equation}\label{eq:defect}
 E(v)=
 \begin{cases}
 0,&1\le K\le4,\\
 K(K-4)/(K+2)^2,&4<K<\infty,\\
 1,&K=\infty .
 \end{cases}
\end{equation}
In the middle case $(1,1)$ attains the supremum.
There exists a pair of defect one if and only if $v^{-1}(0)$
is not a prime ideal.
\end{theorem}
\begin{proof}
The zero range follows from Theorems~\ref{thm:characterization}
and~\ref{thm:powers}. For infinite $K$, either two elements
of weight zero have a sum of positive weight or the ratios in
\eqref{eq:lower-defect} are unbounded. Both give $E(v)=1$.
A triple has defect one if and only if a single entry is
positive. Since $v(-x)=v(x)$, such a triple exists precisely
when the zero locus is not closed under addition.

Suppose $4<K<\infty$ and put $\alpha=\log_2 K>2$. By
Lemma~\ref{lem:artin} the entries of the triple are the
$\alpha$-th powers of the ordinary lengths of $\sigma(x)$,
$\sigma(y)$ and $\sigma(x+y)$. Order the lengths as
$U\le V\le L\le U+V$ and write $a=U^\alpha$, $b=V^\alpha$,
$c=L^\alpha$. When $U=0$ the other lengths agree.
Positive defect requires $c>(\sqrt a+\sqrt b)^2$, and here
\[
 \frac{\partial}{\partial c}
 \left(1-\frac{4(ab+bc+ca)}{(a+b+c)^2}\right)
   =\frac{4((a+b)c+2ab-(a+b)^2)}{(a+b+c)^3}>0.
\]
The maximum over triangles therefore lies on $L=U+V$.
Scale to $U+V=1$ and put $u=U$, $s=1-u$, $0<u\le1/2$.
Writing $S=u^\alpha+s^\alpha$ and $Q=(us)^\alpha$, the defect
on this segment is $1-4R(u)$ with
\[
 R(u)=\frac{S+Q}{(1+S)^2},\qquad
 R'(u)=\frac{S'(1-S-2Q)+Q'(1+S)}{(1+S)^3}.
\]
For $u<1/2$ we have $Q'>0$. Since $S\le1-2us$ and
$Q\le(us)^2$,
\[
 \frac{1+S}{1-S-2Q}\le\frac1{us}
   <\frac{u^{1-\alpha}-s^{1-\alpha}}{s-u}
   =\frac{-S'}{Q'} .
\]
The strict inequality follows because $t^{1-\alpha}-t^{-1}$
decreases strictly on $(0,1)$. Thus $R$ decreases up to $1/2$.
Equality requires lengths proportional to $(1,1,2)$ up to
permutation. The pair $(1,1)$ gives $e(1,1,K)=K(K-4)/(K+2)^2$.
\end{proof}

In particular the guaranteed interval
$[0,2/\log_2 K_\varepsilon]\subseteq\Theta(v)$ for the
multiplicative limit of Proposition~\ref{prop:homogenize} is sharp.
The weights $v(n)=|n|^{\log_2 K_\varepsilon}$ on $\Z$ attain the
bound. If $v(2)\le1$, then $E(v)<1$ already forces $K=1$.
This holds in positive characteristic since $2$ lies in a finite
subring. Under $v\le C\|\cdot\|^2$ on any normed ring, the recovery
theorem gives the dichotomy $E(v)\in\{0,1\}$, since the
multiplicative limit is $v$ itself.

\subsection{The largest pair covariance}

Positive column activities $z_j$ define a probability law whenever
$B_{G,v}(z)>0$. Write
\[
        \Pr_z(J)=\frac{v(\det G_J)z^J}{B_{G,v}(z)},
        \qquad I_i=1_{i\in J}.
\]
Replacing $v$ by $v_{t_*}$ in this law gives, by \eqref{eq:gram},
the projection measure with kernel
\[
 P=Z^{1/2}U^*(UZU^*)^{-1}UZ^{1/2},\qquad Z=\diag(z).
\]
Indeed $P$ projects orthogonally onto the image of $Z^{1/2}U^*$.
Its order-$d$ principal minors give the probabilities by
Cauchy--Binet \cite[\S5]{Lyons}. Differentiating the log
determinant in $\log z_i,\log z_j$ gives
$\Cov(I_i,I_j)=-|P_{ij}|^2$ for $i\ne j$.

In rank two the same constant $K$ governs the defect and the
largest covariance.

\begin{theorem}\label{thm:covariance}
Fix a width $N\ge4$ and put $K=K(v)$. Take the
suprema over all two-row matrices of width $N$ with nonzero
polynomial, positive $z$, and distinct $i,j$, requiring positive
variances for correlation. Then
\[
 4\sup\Cov(I_i,I_j)=\sup\Corr(I_i,I_j)=
 \begin{cases}
 0,& K\le4,\\
 (\sqrt K-2)/(\sqrt K+2),&4<K<\infty,\\
 1,& K=\infty .
 \end{cases}
\]
The suprema are unchanged if every $z_j=1$. Covariance $1/4$ is
attained exactly when $v^{-1}(0)$ is not prime.
\end{theorem}
\begin{proof}
Let $A,B,C,D$ be the unnormalized masses of both selected columns,
only the first, only the second, and neither. The covariance is
$(AD-BC)/(A+B+C+D)^2$. For correlation the denominator becomes
$\sqrt{(A+B)(C+D)(A+C)(B+D)}$. By AM--GM
\[
 (A+B)(C+D)=AD+BC+AC+BD\ge(\sqrt{AD}+\sqrt{BC})^2,
\]
and similarly with $B,C$ exchanged. Also $A+B+C+D\ge
2(\sqrt{AD}+\sqrt{BC})$. Thus when $AD>BC$,
\[
 4\Cov(I_i,I_j),\ \Corr(I_i,I_j)
     \ \le\ \frac{\sqrt{AD}-\sqrt{BC}}{\sqrt{AD}+\sqrt{BC}} .
\]
For $K\le4$ the Hessian of $Axy+Bxz+Cyz+Dz^2$ has at most one
positive eigenvalue by restriction of the original form after
scaling the variables. Its determinant is $2A(BC-AD)\ge0$, so
$AD\le BC$. In $P(1,1)$ a column from each parallel class gives
independence.

Suppose $4<K<\infty$ and $A>0$. Work over $\C$ with
$\alpha=\log_2K$. Absorb $z_j$ by scaling column $j$ by
$z_j^{1/\alpha}$, and send the two selected columns to $e_1,e_2$
by a common change of coordinates, which preserves the law.
Write the others as $u_k(1,t_k)^{\mathsf T}$ with
$\lambda_k=|u_k|^\alpha$. Then
\[
 A=1,\quad B=\sum_k\lambda_k|t_k|^\alpha,\quad C=\sum_k\lambda_k,
 \quad D=\tfrac12\sum_{k,l}\lambda_k\lambda_l|t_k-t_l|^\alpha .
\]
For $C>0$, on the probability space with masses $\lambda_k/C$ the map
$f\mapsto f(x)-f(y)$ into the product space has $L^2$ norm at
most $\sqrt2$ by the variance identity and $L^\infty$ norm at
most two. Riesz--Thorin interpolation gives $L^\alpha$ norm
at most $2^{1-1/\alpha}$. Applying this to $t_k$ yields
$AD\le 2^{\alpha-2}BC=(K/4)BC$. Continuity includes vertical
and zero columns.

For equality use $A(1,1)$ with $z=(\sqrt K,1,\sqrt K,1)$ and
select columns $1,3$. Then $A=D=K$ and $B=C=2\sqrt K$.
With unit activities scale the columns by positive integers
$n,m,n,m$ with $n/m\to\sqrt2$. Since $v(n)=n^\alpha$ the laws
converge to the same one.

Finally let $K=\infty$. Write $z_0=x+y$, $c=v(z_0)>0$,
$m=\max(v(x),v(y))$. If the zero locus is not prime, choose
$m=0$ and take
\[
 \left(\begin{array}{cc|cc}
 z_0&0&x&y\\
 0&z_0^2&-y(3x+y)&x(x+3y)
 \end{array}\right).
\]
Each block has determinant $z_0^3$ and every cross-minor has
weight zero. This gives equal mass on the two disjoint pairs.
Conversely covariance $1/4$ requires both indicators to agree
almost surely and have mean $1/2$. Choose a positive edge
disjoint from the selected pair. All four cross edges have zero
weight, so the Pl\"ucker relation forces failure of additive
closure of the zero locus.

For prime zero locus choose a sequence with $m>0$ and $m/c\to0$.
Since $c/m$ is unbounded, some $h$ satisfies $0<v(h)\ne1$.
Choose $k\in\Z$ so that
$q=v(h)^k$ is within a fixed factor of $(cm)^{-1/2}$ and take
$L$ large enough to make all exponents below nonnegative.
Multiply the columns of $A(x,y)$ respectively by
\[
              h^L,\quad h^{L+k},\quad z_0 h^{L+2k},\quad h^{L+k}.
\]
After division by $v(h)^{2L}cq^2$, the six weights are
\[
       (1/(cq),\ 1,\ 1/(cq),\ qv(x),\ 1,\ qv(y)).
\]
Thus the law tends to equal mass on $13$ and $24$. The indicators
of $1,3$ have covariance tending to $1/4$ and correlation tending
to one. In all examples extra zero columns give any larger width.
\end{proof}

For the supremal correlation $\rho$ on four columns at unit activities,
eliminating $K$ gives
\[
             (3+2\rho+3\rho^2)^2\,E(v)=16\rho(1+\rho)^2 .
\]

\section{Several places}\label{sec:places}

Let $F$ be an infinite field and $V$ a finite set of pairwise
inequivalent nontrivial absolute values, with Archimedean values
normalized by the ordinary modulus. For
$\boldsymbol\beta\in\R^V$ put
\[
 W(x)=\prod_{v\in V}|x|_v^{\beta_v}\quad(x\ne0),\qquad W(0)=0.
\]
We ask which products work in a \emph{fixed} dimension, even
when all minors of every size are required to be nonzero.

\begin{theorem}\label{thm:adelic}
Fix $2\le d\le N-2$. The polynomial $B_{G,W}$ is Lorentzian for
every $d$-by-$N$ matrix over $F$ with all minors nonzero exactly for
\begin{equation}\label{eq:axes}
 \boldsymbol\beta\in
 \{0\}\ \cup\
 \bigcup_{v\ \mathrm{Arch.}}\{t e_v:0<t\le2\}\ \cup\
 \bigcup_{v\ \mathrm{non\text{-}Arch.}}\{t e_v:t>0\}.
\end{equation}
If an exponent is negative or at least two are positive, there
are such matrices whose laws at unit activities converge to
\[
       \tfrac12\delta_{S\cup\{1,4\}}+
       \tfrac12\delta_{S\cup\{2,3\}},
       \qquad |S|=d-2,\quad S\cap[4]=\varnothing .
\]
Over a number field all witnesses can be taken over $\OO_F$.
\end{theorem}
\begin{proof}
For the listed vectors $\sqrt W$ is an absolute value, including
the trivial one. Theorem~\ref{thm:characterization} applies.
Conversely, if $K(W)$ is finite, some positive power of $W$ is an
absolute value. The multiplicative independence of inequivalent
nontrivial absolute values \cite[corollary to Theorem 1]{AW}
forces this value to be trivial or equivalent to a listed place,
since otherwise adjoining it gives a dependence. The same
independence then forces $\boldsymbol\beta$ to be zero or on a
single positive axis. On an Archimedean axis $K(W)=2^t$.

We realize the obstructions in the prescribed dimension. Start
with four columns $(1,t_i)^{\mathsf T}$. If all exponents are
nonnegative and two are positive, prescribe at two such places
the local slopes
\[
 \begin{array}{c|cccc}
 v&0&\epsilon&1&1+\epsilon\\
 w&0&1&\eta&1+\eta
 \end{array}
\]
with $0<|\epsilon|_v,|\eta|_w<1$ tending to zero. At each
other place with nonzero exponent use $(0,a,a+1,1)$ for some
$a\notin\{0,1,-1\}$. The edges $12,34$ shrink at $v$ and $13,24$
at $w$. The two surviving differences have limiting modulus one
at every active place.

If $\beta_v<0$, prescribe $(0,\epsilon,1,1+\epsilon)$ at $v$
and $(0,1,a,a+1)$ at each other active place with the same
exclusions on $a$. Divide the coefficients by
$|\epsilon|_v^{\beta_v}$. The entries for $12,34$ tend to one
and the other four tend to zero. Relabel the two surviving edges
as $14,23$.

For each stage the slopes at each active place are distinct, so
the six normalized coefficients are continuous there, including
for negative exponents. By Artin--Whaples approximation
\cite[Theorem 1]{AW} choose slopes in $F$ making the error in
each normalized coefficient less than $1/n$ at stage $n$.
The limiting Hessian has eigenvalues $1,1,-1,-1$. Its positive
two-plane persists, and the normalized law has the stated limit.
For the remaining excluded case, a single Archimedean $t>2$,
$A(1,1)$ has six nonzero maximal minors and
$\Delta(1,1,2^t)=2^t(4-2^t)<0$.

To lift the four columns, take $S$ to consist of the first $d-2$
coordinate vectors in $F^d$, labelled $5,\ldots,d+2$. In the
quotient by their span prescribe the four witness columns and
choose $N-d-2$ further columns in distinct new projective directions.
Leave their lifts free in the first $d-2$ coordinates, including
the lifts of the four witnesses. Each maximal minor is a nonzero
polynomial in these coordinates. Indeed two of the chosen
projections span the quotient, and elementary column operations
leave the other lifts free to complete the selected coordinate
vectors upstairs. The product of these polynomials is nonzero
and $F$ is infinite, so all maximal minors can be made nonzero
simultaneously. The six minors through $S$ on the four witnesses
are unchanged up to sign. Their Hessian block in the derivative
along $S$ proves failure.

For the limiting laws choose $h\in F^\times$ with $W(h)>1$,
which exists by independence and inversion. Scale the columns
in $S$ by $h^k$ and the extra columns outside $S\cup[4]$ by
$h^{-k}$. At each stage choose $k$ so large that the total
probability of bases missing a column of $S$ or using an extra
column is below $1/n$. This is possible since every such basis
loses at least one factor $W(h)^k$ relative to the six chosen
bases.

Finally a generic invertible left multiplication makes every
smaller minor nonzero. For each choice of $j$ columns, independence
allows $j$ linear forms taking them to the coordinate vectors,
so each required minor is a nonzero polynomial in the multiplying
matrix. Again take their product together with the determinant.
All maximal minor weights change by a common positive factor.
Over a number field one can also clear denominators by a common
nonzero rational integer.
\end{proof}

In degrees $0,1,N$ every exponent vector works, as it does for
$d=N-1$ by Corollary~\ref{cor:optimal-columns} and its proof.
For a product outside the nonnegative axes $K(W)=\infty$ and
$E(W)=1$. On a nonnegative axis the defect follows from
\eqref{eq:defect} with $K=1$ or $K=2^t$.

For the two rational primes in the introduction, use the standard
$p$-adic and $q$-adic values. With $a=p^{-n\beta_p}$ and
$b=q^{-n\beta_q}$ the Hessian is exactly
\[
 \begin{pmatrix}
 0&a&b&1\\a&0&1&b\\b&1&0&a\\1&b&a&0
 \end{pmatrix}.
\]
Its eigenvalues are $1+a+b,1-a-b,a-b-1,b-a-1$. At unit activities
both indicators $I_1,I_4$ have mean $1/2$, and
\[
                 \Cov(I_1,I_4)=\frac{1-a-b}{4(1+a+b)} .
\]
The covariance changes sign exactly when the second eigenvalue
does. For every $\beta_p,\beta_q>0$ it tends to $1/4$.

\end{document}